\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newcommand{\pubdate}{25 November 2026}
\newcommand{\paperdoi}{10.5281/zenodo.24523936}
\newcommand{\mergeddoi}{10.5281/zenodo.24523931}
\newcommand{\cl}[1]{\lceil #1\rceil}
\renewcommand{\lg}{\log_2}

\hypersetup{pdftitle={Sorting networks on 13 inputs need at least 44 comparators},
  pdfauthor={Tejasvi Singh Tomar}}

\title{Sorting networks on 13 inputs need at least 44 comparators}
\author{Tejasvi Singh Tomar}

\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}
\date{\pubdate}

\begin{document}

\maketitle

\noindent\textbf{Notice.} This paper has been merged into the paper \emph{Sorting networks on 13 inputs need 45
comparators}, version~6~\cite{S45} (\href{https://doi.org/\mergeddoi}{doi:\mergeddoi}), which supersedes it. Every
result of versions~1 to~6 of this paper is proved there. The values $P(2,N)=\cl{\lg F(N)}$ for $3\le N\le32$ are
Theorem~1.2 of~\cite{S45}. In Section~1 of~\cite{S45}, the bound $S(13)\ge44$ follows from that theorem and Harder's
$S(11)=35$, and Theorem~1.1 of~\cite{S45} improves it to $S(13)\ge45$; with Juill\'e's network this gives
$S(13)=45$. Section~14 of~\cite{S45} proves the twenty lower bounds of Corollary~1.3 of this
paper ($13\le N\le32$) without using Theorem~1.1 of~\cite{S45}. Corollary~1.3 of~\cite{S45} raises each of them by
one.

The programs, logs, independent checks and Lean proofs of this paper are archived as~\cite{Supp}. Their README files
use the numbering of results and sections shared by versions~5 and~6, and the table below shows where each numbered
item appears in~\cite{S45}. Versions~1 to~6 of this paper stay available on Zenodo; version~6 is
\href{https://doi.org/10.5281/zenodo.23730883}{doi:10.5281/zenodo.23730883}.

\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}@{}}
\toprule
in this paper & in~\cite{S45}\\
\midrule
Theorem~1.1 ($S(13)\ge44$) & Section~1, ``Two values in the suffix''; improved to $45$ by Theorem~1.1; in Lean, Appendix~A.6\\
Theorem~1.2 & Theorem~1.2\\
Corollary~1.3 & Corollary~1.3, which raises each bound by one; its proof in Section~14 also gives the bounds of this paper without Theorem~1.1\\
Definition~2.1; Lemmas~2.2, 2.3 and~2.4; Proposition~2.5; Table~1 & Definition~2.2; Lemmas~2.3, 2.4 and~2.5; Proposition~2.6; Table~1\\
Section~3, results 3.1 to 3.12 & Section~3, the same numbers; Corollary~3.11 writes $\nu(N)$ for $\beta(N)$\\
Sections~4.1 to~4.4; Proposition~4.1; Lemmas~4.2 to~4.4 & the same numbers\\
Section~5; Theorem~5.1; Table~2 & Section~4.5; Theorem~4.5; Table~2\\
Section~6 & Section~4.6 and Appendix~B\\
Table~3 (in Section~6 of version~5, in Appendix~A of version~6) & Table~6\\
Section~7 & Appendices~A.1, A.2 and~A.6\\
Section~8; Table~4 (version~5 only) & Section~14; Table~4\\
Appendix~A (version~6) & Appendix~B\\
\bottomrule
\end{tabular}
\end{center}

{\raggedright\noindent This notice is version~7 of this paper (\href{https://doi.org/\paperdoi}{doi:\paperdoi}; all versions,
\href{https://doi.org/10.5281/zenodo.23453292}{doi:10.5281/zenodo.23453292}). The text is under CC BY 4.0.\par}

\end{document}